\documentclass[12pt,a4paper]{article}
\usepackage[margin=27mm,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite configurations and dense generation by conjugate finite subgroups},pdfauthor={Tae Coshida}}
\definecolor{ink}{RGB}{19,65,85}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\hh}{\mathfrak h}
\newcommand{\ttt}{\mathfrak t}
\newcommand{\St}{\operatorname{Stab}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\noindent{\color{ink}\LARGE\bfseries Finite configurations and dense generation\\[4pt]
by conjugate finite subgroups\par}
\vspace{6pt}
\noindent Tae Coshida\quad{\small Independent researcher. ORCID: \href{https://orcid.org/0009-0005-8592-8389}{0009-0005-8592-8389}}\par
\vspace{6pt}
\noindent\textbf{Abstract.}
We ask how many finite point sets reproduce the fixed points of a compact
Euclidean figure in every action with closed stabilizers. The minimum is one,
two or countably infinite. The distinction between the first two cases depends
on the embedded action. The obstruction to finiteness is a circle quotient.
We give a compact Lie group proof using a finite subgroup with finite
centralizer, and exhibit all three values in dimension four.

\sect{What a family of configurations tests}
Put $G=\operatorname{Isom}(\R^n)$, $n\ge 0$. Write $\St$ for the full setwise
stabilizer in $G$. For nonempty compact $M$ let $H=\St(M)$.
The function $x\mapsto\max_{y\in M}\|x-y\|^2$ is coercive and strictly convex
(subtract $\|x\|^2$ to obtain a convex function). Its unique minimizer is fixed
by $H$. Taking this point as origin makes $H$ a closed subgroup of $O(n)$,
hence a compact Lie group.

For any $G$-set $X$ with closed point stabilizers, evaluation at $eH$
identifies equivariant maps $G/H\to X$ with $X^H$, by $gH\mapsto gx$
for $x\in X^H$. A nonempty family of nonempty finite sets $F_i$ replaces $M$
if for every such $X$,
\[
  \bigcap_i X^{\St(F_i)}=X^H.
\]
This tests the closed group $L=\overline{\langle\St(F_i):i\rangle}$.
Indeed, the left side equals $X^L$ by closedness. Testing $eH$ in $G/H$
and $eL$ in $G/L$ gives both inclusions, so replacement means $L=H$.
Combining the $F_i$ into a single ordered tuple would test the intersection
of their stabilizers, a different operation. Let $r(M)$ be the least cardinality of a replacing family.

\begin{thm}\label{class}
Call $H$ of block form if for some orthogonal splitting $\R^n=W\oplus U$,
\[
 H=\{\operatorname{diag}(d,u):d\in D,\ u\in O(U)\},
 \qquad D\le O(W)\ \text{finite}.
\]
With $\T=S^1$, the mutually exclusive cases are
\[
 r(M)=\begin{cases}
 1 & H\text{ has block form},\\
 2 & H\text{ lacks block form and has no continuous quotient }\T,\\
 \aleph_0 & H\text{ admits a continuous surjection onto }\T.
 \end{cases}
\]
In the second case the sets may be chosen congruent. For $n\le3$ only the
first case occurs. For every $n\ge4$ a union of three circles and $n-4$
isolated points can require $\aleph_0$ sets.
\end{thm}

\newpage
\sect{A finite subgroup meeting every component}
We first prove the group statement behind the upper bound of two.
Write $H^0$ for the identity component, and $T[m]$ for the kernel of
multiplication by $m$ on a torus $T$.
\begin{thm}\label{dense}
Let $H$ be any compact Lie group with no continuous quotient $\T$.
Let $T$ be a maximal torus of $H^0$, $N=N_H(T)$, $d=|N/T|$,
$r=\dim T$, and $m=\operatorname{lcm}(3,d)$. There is a finite $A\le N$
of order $dm^r$ for which
\[
 \overline{\langle A,hAh^{-1}\rangle}=H
\]
for all $h\in H^0$ outside a countable union of closed Haar-null sets.
Conversely, dense generation by finitely many finite subgroups rules out
a continuous circle quotient.
\end{thm}
\begin{proof}[Construction of $A$]
Maximal torus conjugacy gives $H=H^0N$. The group $Q=N/T$ is finite
since its kernel over $H/H^0$ is the Weyl group of $H^0$.
We give the finite supplement argument explicitly (compare \cite[Lemma 3.6]{G}).
Choose a normalized section $s:Q\to N$. Write $T$ additively and put
$c(p,q)=s(p)s(q)s(pq)^{-1}\in T$. The conjugation action of $Q$ is well
defined. Summing the cocycle identity over the last variable gives
\[
 d\,c(p,q)=b(p)+p b(q)-b(pq),\qquad b(p)=\sum_{v\in Q}c(p,v).
\]
By divisibility take $d\,a(p)=b(p)$ with $a(1)=0$. Replacing $s(p)$
by $s'(p)=(-a(p))s(p)$ makes all defects lie in $T[d]$. Hence
$A=T[m]s'(Q)$ is a finite subgroup of the stated order, surjecting onto $Q$.

We claim $\hh^A=0$ for the adjoint action on $\hh=\Lie(H)$.
In the complexified root decomposition, every root $\alpha$ is nontrivial
on $T[3]$ since $\alpha$ paired with its coroot is $2$.
Thus $\hh^{T[3]}=\ttt=\Lie(T)$. The ordinary Weyl group fixes in $\ttt$
precisely the central Lie algebra, by its root reflections. Hence $\hh^A$
identifies with the $F=H/H^0$ invariants in $\Lie(V)$, where
$S=[H^0,H^0]$ and $V=H^0/S$ is a torus. Here the central Lie algebra
maps isomorphically and $H$-equivariantly onto $\Lie(V)$.

If these invariants were nonzero, averaging on the dual would give a
nonzero invariant character $\chi$ in the character lattice of $V$.
Indeed the invariant dual space has the same dimension and is defined over
$\mathbb Q$ in a lattice basis. In $H/S$, take representatives $r_i$ of
the cosets of $V$ and write $gr_i=r_{\pi_g(i)}v_i(g)$.
Then $g\mapsto\prod_i\chi(v_i(g))$ is a continuous homomorphism by the
permutation rule, and restricts to $\chi^{|F|}$ on $V$. This is onto $\T$
by connectedness, a contradiction. In particular $C_H(A)$ is finite, since its Lie algebra is zero.
\end{proof}

\newpage
\sect{Why two conjugates suffice}
\begin{lem}\label{generic}
Suppose a finite $A\le H$ meets every component of a compact Lie group
$H$ and $\hh^A=0$. Then the exceptional set of $h$ in
Theorem~\ref{dense} is contained in a countable union of lower-dimensional
closed submanifolds of $H^0$.
\end{lem}
\begin{proof}
For any closed subgroup $L\le H$, the space $(H/L)^A$ is finite
(cf.\ \cite[Section 2]{F}). At any fixed coset $xL$ the tangent representation
is a quotient of $\hh$ by $\Ad(x)\Lie(L)$, via the orbit map at that
coset. Taking $A$-invariants is exact by averaging. The fixed tangent
space is therefore zero. An invariant metric and its exponential chart
show that the fixed points are isolated, and compactness gives finiteness.

There are at most countably many conjugacy classes of closed subgroups
of $H$ by Palais \cite[Corollary 1.7.27]{P}. For each representative $L$,
the conjugates containing $A$ are parametrized, possibly with repetition,
by $(H/L)^A$. Thus only countably many proper closed subgroups $K$
contain $A$. Each has smaller dimension than $H$, since otherwise it
contains $H^0$ and meets every component. For any such $K$,
\[
 hAh^{-1}\le K\quad\Longleftrightarrow\quad h^{-1}K\in(H/K)^A.
\]
This confines $h$ to finitely many right cosets of $K$, intersected with
$H^0$. Every failure of dense generation occurs in this list by taking
$K$ to be the closure of the generated subgroup.
\end{proof}
\begin{proof}[Conclusion of Theorem~\ref{dense}]
Apply Lemma~\ref{generic} to the subgroup constructed above. For the converse,
finitely many finite subgroups of $\T$ generate a finite subgroup, as is
seen by taking the least common multiple of their orders.
\end{proof}

\noindent\textbf{The countable bound.}
For any compact Lie group $H$, torsion elements are dense
\cite[Lemma 4.2]{R}. Indeed, for $x\in H$ the closure $C$ of its powers
is compact abelian Lie. If $q=|C/C^0|$, take $y\in C^0$ with $y^q=x^q$.
Then $xy^{-1}$ is torsion and $y$ is a limit of torsion points in the
torus $C^0$. Their products with $xy^{-1}$ approximate $x$.
Second countability now gives a countable dense set of torsion elements.
Their cyclic subgroups suffice, independently of Theorem~\ref{dense}.

\noindent\textbf{Relation to generation results.}
The circle obstruction is related to \cite[Corollary 2.5 and Remark 2.6]{BG}.
In the connected compact semisimple case two conjugate maximal tori
generate densely for generic conjugation. Indeed only finitely many connected
closed subgroups contain $T$, by the one-dimensional root spaces. For a
proper such $L$, the condition $hTh^{-1}\le L$ implies $h\in L N_H(T)$
by torus conjugacy in $L$, a null set. The closure generated by the tori is
connected. Such a pair gives a dense pair of conjugate elements by taking a dense
cyclic generator of the first torus and its conjugate. Openness
\cite[Theorem 2.4(a)]{C} then permits torsion approximation. The argument
above also treats a positive-dimensional torus quotient of $H^0$ on
which the other components act without fixed vectors.

\newpage
\sect{Realizing the stabilizers}
\begin{lem}\label{clusters}
For finite $D\le O(W)$ there is a finite affinely spanning set in $W$
with full Euclidean stabilizer exactly $D$.
\end{lem}
\begin{proof}
In dimension zero take the origin. In dimension one use the asymmetric
template $\{0,1,3\}$. In dimension $s\ge2$ use
$\{0,2e_1,2^2e_2,\ldots,2^s e_s\}$. Its squared edge lengths have distinct
base-four expansions, so every edge and hence every vertex is fixed by
any symmetry. Affine spanning gives trivial ambient stabilizer.

Choose $p$ outside the fixed spaces of all nonidentity elements of $D$.
For $D\ne1$ let $\delta$ be the minimum separation of its orbit. Put a
translated, scaled template $P$ inside $B(p,\delta/5)$. The graph joining
pairs at distance less than $\delta/2$ in $\bigcup_{a\in D}aP$ has precisely
the sets $aP$ as its components. A symmetry sends $P$ to some $aP$ and
therefore equals $a$. All $a\in D$ work. For $D=1$ use the template alone.
Compare the representation approach of \cite[Theorem 1]{Pat}.
\end{proof}

\begin{proof}[Proof of the classification in Theorem~\ref{class}]
Any symmetry of a finite nonempty $F$ fixes its centroid $b$. About $b$,
its full stabilizer is the direct product of the finite symmetry group on
$W=\operatorname{span}(F-b)$ and $O(W^\perp)$, since all orthogonal
extensions are allowed. Finiteness follows from faithful permutation of $F$
on its affine hull. When $\St(F)=H$, changing the origin from $b$ to the
chosen fixed point of $H$ leaves the linear action unchanged. Conversely,
Lemma~\ref{clusters} on $W$ realizes any such block group in the ambient space.

If $\phi:H\to\T$ is a continuous surjection, each replacing stabilizer lies
in $H$. Its pointwise kernel on $F_i$ is $O(k)$ for the normal dimension
$k$, generated by reflections (trivial for $k=0$). Its image lies in
$\{\pm1\}$ and the permutation quotient is finite. Thus finitely many
such stabilizers have jointly finite image after taking the closed
generated group, contradicting surjectivity. The countable bound and
Lemma~\ref{clusters} give equality in this case. Without a circle quotient
use Theorem~\ref{dense} and realize $A$ by $F$. Then $F,hF$ suffice.
\end{proof}

\noindent\textbf{Dimensions at most three.}
Finite $H$ is covered. Infinite $H$ has positive-dimensional $H^0$.
In dimension two this contains all rotations, and their orbits force
$O(2)$. In dimension three the cross product excludes a two-dimensional
Lie subalgebra of $\mathfrak{so}(3)$. Full rotations force $O(3)$ by
spherical orbits. Otherwise $H^0$ rotates about an axis. Its normalizer
preserves the axis, and its circular orbits force every plane reflection
through it. Thus $H$ is $O(2)\times1$ or $O(2)\times O(1)$ in axial
coordinates. Both have block form.

\newpage
\sect{Three circles and the role of the embedding}
For $a\in\C$ let $P_a:\R^2\to\C^2$ send $z$ to $(z,az)$, identifying
$\R^2$ with $\C$. Take the union of $P_a(\T)$ for $a=0,i,1+i$.
The three connected components have distinct squared radii $1,2,3$.
An isometry of the union fixes each circle, hence its center $0$.
It acts by $gP_a=P_a R_a$ for $R_a\in O(2)$, since $P_a$ is a scaled
isometric embedding. The real Gram blocks satisfy
\[
 R_a^{\mathsf T}(P_a^{\mathsf T}P_b) R_b=P_a^{\mathsf T}P_b,\qquad
 P_0^{\mathsf T}P_b=I,\qquad
 P_i^{\mathsf T}P_{1+i}=\begin{pmatrix}2&1\\-1&2\end{pmatrix}.
\]
Thus all $R_a$ coincide. Commuting with the last block forces determinant
$+1$, since its skew part is a nonzero multiple of the area form.
The first two planes span $\R^4$, and all simultaneous complex rotations work.
The full stabilizer is the scalar circle. In higher dimensions add the
isolated points $j e_{4+j}$ for $1\le j\le n-4$. The circle components
still fix the center and their span, and distinct norms fix the remaining
basis directions. This proves the last assertion of Theorem~\ref{class}. For the related
complex triple-product invariant see \cite[Eq.\ (1.4)]{CW}.

\noindent\textbf{A second example.}
Replace $0,i,1+i$ by $0,1,2$. Now the last block is $3I$ and the full
stabilizer is $\{\operatorname{diag}(R,R):R\in O(2)\}$. It has no circle
quotient, yet its identity component fixes only $0$. Any invariant finite
set would have to lie there by connectedness, giving too much symmetry.
Thus $r=2$. The standard action $\operatorname{diag}(R,I_2)$ has $r=1$
by Lemma~\ref{clusters} on the fixed plane. This also explains why the
abstract group alone cannot decide the minimum.

{\small\noindent\textbf{AI use and verification.}
The original concept is Tae Coshida's. The mathematics and the text were
developed with substantial AI assistance. Anthropic Claude produced the
definitions, statements and proofs of the earlier Japanese draft (version 4).
GPT 6.2 Instant, Neon and Astra reviewed drafts and supplied corrections,
including the first three-circle example (GPT 6.2 Instant) and the proof on
which Lemma~\ref{clusters} is based (Astra). AI systems also assisted with this
English note. Individual contributions have not been fully reconciled. These
reviews are not human peer review. Nothing here has been formalized in Lean,
and novelty has not been confirmed.\par}

\begingroup\small\raggedright

\endgroup
\end{document}